\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs,longtable,tabularx,array}
\usepackage{graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage{enumitem}
\usepackage[unicode,colorlinks=true,linkcolor=blue,urlcolor=blue, citecolor=blue]{hyperref}
\hypersetup{pdftitle={Exact directed L/X diameter of the symmetric group}}
 \usepackage{authblk}

\setlist{itemsep=2pt,topsep=5pt}
\newcommand{\res}[2]{\left[#1\right]_{#2}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\Lop}{\mathrm{L}}
\newcommand{\Xop}{\mathrm{X}}
\newcommand{\moves}{\text{moves}}
\newcommand{\swaps}{\text{swaps}}
\newcommand{\shifts}{\text{shifts}}
\definecolor{lxblue}{RGB}{32,105,168}
\definecolor{lxorange}{RGB}{188,99,27}
\tikzset{card/.style={draw=lxblue,rounded corners=2pt,fill=blue!4,
 minimum width=7mm,minimum height=8mm,font=\small},
 point/.style={circle,draw=lxblue,fill=blue!4,inner sep=2pt,font=\small},
 arr/.style={-{Stealth[length=2mm]},thick,lxblue}}
\title{Exact diameter of the symmetric group with LX generators}

\author[1]{S.~Uskov}
\author[2]{A.~Chervov}
\author[3]{F.~Levkovich-Maslyuk}
\author[4]{I.~Litvak}
\author[5]{A.~Smolensky}
\author[6]{A.~Soibelman}

\affil[1]{Independent researcher\\
  {\normalfont\nolinkurl{specm32@gmail.com}}}

\affil[2]{Institute Imagine, Paris, France\\
  {\normalfont\nolinkurl{al.chervov@gmail.com}}}

\affil[3]{Centre for Mathematical Science,
  City St George's, University of London,
  Northampton Square, EC1V 0HB, London, UK\\
  {\normalfont\nolinkurl{fedor.levkovich@gmail.com}}}

\affil[4]{Independent researcher\\
  {\normalfont\nolinkurl{Vanya.litvak@gmail.com}}}

\affil[5]{Neapolis University Pafos, Cyprus\\
  {\normalfont\nolinkurl{andrei.smolensky@gmail.com}}}

\affil[6]{IHES, France\\
  {\normalfont\nolinkurl{asoibelman@gmail.com}}}

\date{}
\begin{document}
\maketitle

\begin{abstract}
We prove an exact formula for the diameter of the directed Cayley graph for the symmetric group $S_n$ with generators $L$ (left cyclic shift) and $X$ (exchange of the first two elements). For every $n \geq 5$, we show that the diameter equals $(3n^2-8n+12)/4$ for even $n$ and $(3n^2-8n+9)/4$ for odd $n$. This resolves a longstanding question first proposed in the 1960's and refined in more recent work. The proof is AI-assisted and is based on a variety of combinatorial arguments. We also describe the agentic system we developed that led to this proof and looks highly promising for attacking other questions of this type. An accompanying Lean 4 formalization rigorously verifies the result.
\end{abstract}

\tableofcontents
\bigskip


\newpage 
\section{Introduction}

In this paper we study the following problem. Consider a permutation of the integers $1,2,\dots,n$, and consider two operations: $L$, a left cyclic shift, and $X$, exchange of the first two elements. How many operations does it take to sort the sequence, in the worst case? Despite its elementary formulation, this combinatorial problem is far  from trivial. In group theory terms, it provides the diameter of the directed Cayley graph of the permutation group $S_n$ when generated by elements $L$ and $X$ (notice the graph is directed here because we do not include the inverse $L^{-1}$ generator).

This question was first proposed in the 1960's in \cite{glushkov1968}, while a precise conjecture for the result was stated recently in \cite{cayleypygrowth} (a more detailed review of the literature is given in the next section). Here we prove this conjecture and thus resolve this longstanding open question. Ultimately, one of our motivations is attacking the celebrated Babai-type conjecture of establishing a polynomial bound on the $S_n$ diameter with \textit{arbitrary} generators \cite{BabaiSeress1988,BabaiSeress1992,BabaiBealsSeress2004,BreuillardGreenTao2011,HelfgottSeress2014} which is however far beyond the scope of the present work.\footnote{We also hope the results of this work and proofs for other related settings may help advance the `holographic'-like  duality conjectured in \cite{CayleyPyHolography2026}.} 

Initially we attempted to attack the problem by usual LLM tools -- direct conversations with LLMs such as GPT Astra or Claude Fable 5.1/Opus 5.5. In our experiments we found that this approach does not lead to success (or perhaps would require a huge token budget). This highlights the difficulty of this problem. For example, the models typically get stuck at pursuing microscopic improvements of known upper bounds for the desired quantity (diameter) rather than developing new ideas.

Remarkably, we were able to circumvent this obstacle and indeed obtain a proof -- by developing an LLM-powered agentic system. We describe it in more detail in the next subsection. We also provide a Lean formalization of the result, see section \ref{sec:lean}. While currently we have not understood the proof in detail, we hope that, together with a description of our workflow, it will still be of use to the community.

Our agentic system has shown itself to be quite powerful while staying at reasonable amounts of token spend and compute. It is this system that obtained the proof we present (with relatively minor human intervention that mainly amounted to agent orchestration rather than mathematical input). We already have evidence of its high efficiency in obtaining proofs of other conjectures of this type. We hope to explore its highly promising full capabilities in the future.

\subsection{Agentic system}

To obtain the proof presented in this paper we used an agentic system developed primarily by one of the authors (S. Uskov) and available at the public GitHub repository (\href{https://github.com/snow-ghost/research-team/}{link}). It establishes a `Research Team' consisting of several agents powered by an LLM (we mainly used GPT Astra in this work). The system provides skills and instructions including  reasoning frameworks that encourage the agents to use a range of reasoning strategies and tricks -- such as looking for counterexamples, trying to reformulate the problem in different ways, etc. Overall it is a prototype platform for coordinating AI-assisted research in mathematics, under human supervision. It combines a web interface, a Go server, and a persistent database to organize conjectures, lemmas, dependencies, research tasks, and attempts at problems. Configurable agents --including Codex, Claude Code, OpenCode, and Coddy Agent -- take on distinct tasks such as finding proofs, searching for counterexamples, formalizing arguments in Lean, and reviewing results. A planner proposes overall research strategies, while execution and repair cycles advance approved tasks. Lean code is used to check candidates against a fixed formal statement, and the human operator provides final acceptance of the results in some cases. The system also records versioned evidence, reviews, failed approaches, and reusable accepted lemmas, allowing research results to accumulate across attempts (and, when enabled, across projects). Full technical details can be found at the repository linked to above.

\subsection{AI statement}

Section 1 of the paper is mostly human-written, while the subsequent text and figures, including the proof, are AI-generated with minor human edits. The proof was obtained by our agentic system with relatively minor human intervention that amounted mostly to workflow orchestration. We mainly used GPT-6 Astra (with reasoning level from Medium to Ultra) within the agentic system as well as within OpenAI Codex. We also used Opus 5.5 for minor checks and editing.

\section{Related work}

\paragraph{The original problem and earlier bounds.}
The two-generator LX problem goes back to Glushkov's work on `completeness
of operation systems' in computers~\cite{glushkov1968}. The historical
account by Glukhov and Zubov~\cite[pp.~20--21]{glukhovzubov1999} records
Glushkov's upper bound $2n^2$, Pogorelov's subsequent quadratic bounds
in 1973~\cite{pogorelov1973}, and Zubov's asymptotic result
$D(n)\sim3n^2/4$, attributed there to 1979. Zubov's later paper treats
diameter bounds for a complete cycle and a transposition~\cite{zubov1998}.
His subsequent work studies representations using generalized inversions
and sorting using circular inversions~\cite{zubov2010,zubov2016}.
These early results do not specify the parity-dependent
constant terms in the exact formula proved here.

\paragraph{The precise conjecture and computations.}
The exact formula for the diameters was conjectured very recently by Chervov and collaborators in their CayleyPy growth
paper~\cite{cayleypygrowth}. They report exhaustive diameter computations
through $n=15$. Thus the attribution distinguishes Glushkov's original
problem from this later precise conjecture. The directed diameter
sequence is recorded as OEIS A039745~\cite{oeisdiameter}. Moreover, OEIS A378881 records
computational examples of permutations at maximum directed
distance~\cite{oeisextremal}. The present argument proves the conjectured
formula uniformly for all $n\ge5$. 

\paragraph{Related questions.}
The CayleyPy reinforcement-learning study~\cite{cayleypyrl} supplies
pathfinding methods and diameter bounds chiefly for the three-generator
system $L,R,X$, where $R=L^{-1}$ also costs one move. Its bounds therefore
concern a different metric from the directed $L,X$ metric of this paper.
Kuppili and Chitturi~\cite{kuppilichitturi2020} use the same two moves,
calling them $L,E$, but study sorting the reversed permutation rather
than the maximum distance over all permutations.

The same directed graph is also called the sigma--tau graph. Williams'
preprint~\cite{williams2013} and the later work of Sawada and
Williams~\cite{sawadawilliams2020} concern Hamilton paths and cycles in
that graph. Their objective is to visit every permutation, rather than
to determine the longest shortest path. Adin, Alon, and
Roichman~\cite{adinalonroichman2025} determine the adjacent-swap diameter
for circular permutations, where cyclic rotations identify arrangements.
That problem does not charge shifts or specify a final starting marker,
whereas both are essential to the constants in the present formula.

The proof below includes its combinatorial estimates explicitly.
For background on comparing ordinary inversion count with total
absolute displacement, see Diaconis and Graham~\cite{diaconisgraham1977}.

\bigskip

Note added: we learned that after our proof was completed A. Guerrieri also independently obtained \cite{GuerrieriInPreparation} the proof of several related conjectures from \cite{cayleypygrowth} (though not specifically the one we prove here).

\section{The moves}\label{sec:moves}
We will describe the setting of the problem in the following way. We start with cards labelled $0,1,\ldots,n-1$, where $n$ is the number of cards.
All labels are distinct. We have the following L and X moves:

\textbf{Shift $\Lop$:} Left cyclic shift. Equivalently, we remove the first card and place it at the end.

\textbf{Swap $\Xop$:} exchange the first and second cards.
Figure~\ref{fig:operations} shows both
operations applied to the same row.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=11mm]
\foreach \v [count=\i from 0] in {2,0,4,1,3}
 \node[card] at (\i,2) {\v};
\node[anchor=east] at (-.6,2) {Starting row};
\foreach \v [count=\i from 0] in {0,4,1,3,2}
 \node[card] at (\i,1) {\v};
\node[anchor=east] at (-.6,1) {After $\Lop$};
\foreach \v [count=\i from 0] in {0,2,4,1,3}
 \node[card] at (\i,0) {\v};
\node[anchor=east] at (-.6,0) {After $\Xop$};
\end{tikzpicture}
\caption{Two operations on five cards. The shift moves card 2 to the end;
the swap exchanges cards 2 and 0.}\label{fig:operations}
\end{figure}

The target row is $(0,1,2,\ldots,n-1)$. A backward shift is not a single
permitted move: moving the last card to the front using $\Lop$ requires
$n-1$ shifts.

For each starting row, take the length of a shortest solution. The maximum
of these lengths is the \textbf{diameter}, denoted by $D(n)$. For example,
$D(5)=11$ asserts both that every row of five cards can be sorted in at most
11 moves and that some row cannot be sorted in 10 moves.

The same diameter governs transitions between arbitrary pairs of rows.
Given a target row, rename its first card 0, its second card 1, and so on.
The target becomes the increasing row. Renaming cards changes neither
operation and therefore preserves the length of every shortest transition.

\section{The exact formula}\label{sec:formula}
For $n\ge5$, the result is
\[
D(n)=
\begin{cases}
\frac34 n^2-2n+3,&n\text{ even},\\[4pt]
\frac34 n^2-2n+\frac94,&n\text{ odd}.
\end{cases}
\]
Write $B$ for the appropriate right-hand side. To prove $D(n)=B$, we prove
that every row has a solution of length at most $B$, and that some row
has no solution shorter than $B$. These are the upper and lower bounds.

For six and seven cards, respectively,
\[
D(6)=\frac34\cdot36-12+3=27-12+3=18,
\qquad
D(7)=\frac34\cdot49-14+\frac94=25.
\]
\begin{center}
\begin{tabular}{lrrrrrr}\toprule
$n$&5&6&7&8&9&10\\
$D(n)$&11&18&25&35&45&58\\\bottomrule
\end{tabular}
\end{center}
This is the formula of~\cite[Conjecture~11]{cayleypygrowth}.
The formulas for the even and odd cases differ only in their constant terms. A function given by
different polynomials for different residue classes is called a
\textbf{quasipolynomial}; here the residue class is the parity of $n$.

An explicit route proves only an upper bound for its starting row.
Proving that a route is shortest requires excluding every shorter solution.

\section{Eleven moves on five cards}\label{sec:five}
Consider the row $(1,0,3,4,2)$.
\begin{center}
\begin{tabular}{rcl}\toprule
Step&Operation&Row after the operation\\\midrule
0&--&$(1,0,3,4,2)$\\
1&$\Lop$&$(0,3,4,2,1)$\\
2&$\Lop$&$(3,4,2,1,0)$\\
3&$\Lop$&$(4,2,1,0,3)$\\
4&$\Lop$&$(2,1,0,3,4)$\\
5&$\Xop$&$(1,2,0,3,4)$\\
6&$\Lop$&$(2,0,3,4,1)$\\
7&$\Lop$&$(0,3,4,1,2)$\\
8&$\Xop$&$(3,0,4,1,2)$\\
9&$\Lop$&$(0,4,1,2,3)$\\
10&$\Xop$&$(4,0,1,2,3)$\\
11&$\Lop$&$(0,1,2,3,4)$\\\bottomrule
\end{tabular}
\end{center}
There are eight shifts and three swaps. After step 10, the circular order
is already correct. The last shift makes the row begin with 0, and it
must be included in the exact move count.

For five cards, all minimum distances can be checked by finite enumeration.
Start at the increasing row. At each stage, construct predecessors of rows
already found by applying $\Xop$ or moving the last card to the front.
The backward shift is used to find a predecessor; it is not an allowed
forward move in a solution.

Record each new row only when it first appears. The stage at which a row
first appears is its minimum distance to the target using the permitted
operations. The resulting counts are
\begin{center}
\begin{tabular}{rrrr}\toprule
Distance&Rows&Distance&Rows\\\midrule
0&1&6&15\\
1&2&7&20\\
2&3&8&22\\
3&5&9&19\\
4&8&10&11\\
5&12&11&2\\\bottomrule
\end{tabular}
\end{center}
The counts sum to $120=5\cdot4\cdot3\cdot2\cdot1$, so they cover every
permutation of five cards. The example first appears at stage 11. Its
solution is therefore shortest, and $D(5)=11$. This enumeration applies
only to five cards.

\section{Cards on a circle and the starting marker}\label{sec:circle}
Arrange the positions on a circle and label them $0,\ldots,n-1$. Add a
marker indicating where the row currently starts.

Under $\Lop$, the cards remain in their circular positions and the marker
advances by one position. Under $\Xop$, the cards at the marker and at the
next position are exchanged. After $n$ shifts, the marker returns to its
starting position.

To distinguish full turns, repeat the circle along an infinite line.
After positions $0,\ldots,n-1$, put positions $n,\ldots,2n-1$, then another
copy, and continue. The line also extends to negative coordinates.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=7mm,y=9mm]
\draw[arr] (-.5,0)--(12.8,0);
\foreach \i in {0,...,12}{
 \pgfmathtruncatemacro{\r}{mod(\i,5)}
 \node[point] at (\i,0) {\r};
 \node[font=\scriptsize,below=4mm] at (\i,0) {\i};}
\draw[arr,lxorange] (2,.4) to[bend left=22] node[above,font=\small] {$+5$} (7,.4);
\draw[arr,lxorange] (7,.4) to[bend left=22] node[above,font=\small] {$+5$} (12,.4);
\node[font=\small,anchor=west] at (0,-1.5) {Inside circles: circular positions; below: integer coordinates.};
\end{tikzpicture}
\caption{Unrolling a circle with five positions. Coordinates 2, 7, and 12
represent the same circular position on different turns.}\label{fig:unroll}
\end{figure}

The displacement from coordinate 2 to coordinate 7 is $+5$, whereas that
from 2 to 12 is $+10$. Both return to circular position 2, but they use
different numbers of turns. Integer coordinates must therefore be retained
when estimating the number of moves.

\section{Move conventions and position labels}\label{sec:displacements}
We distinguish three quantities:
\begin{itemize}
\item the \textbf{label} written on a card;
\item the card's \textbf{initial position}, before any move;
\item the card's \textbf{target coordinate} on the unrolled line.
\end{itemize}
Let $p(i)$ be the label of the card initially at position $i$. The symbol
$p$ denotes the entire starting row: $p(2)=4$ means that position 2
initially contains card 4.

Let $T_i$ be the target coordinate of the card initially at position $i$.
The index $i$ always refers to that initial position. The displacement of
this card is
\[
u_i=T_i-i.
\]
A positive displacement is to the right and a negative displacement is
to the left. Displacement is final coordinate minus initial coordinate.
A card that moves back and forth can travel farther than the magnitude of
its displacement.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=14mm,y=10mm]
\draw[arr] (-.3,0)--(5,0);
\foreach \i in {0,...,4}{\draw (\i,.08)--(\i,-.08);\node[below] at (\i,-.08) {\i};}
\node[card] (a) at (2,.6) {4};
\node[card,dashed] (b) at (4,.6) {4};
\draw[arr,lxorange] (2,1.15)--node[above] {$u_2=4-2=+2$}(4,1.15);
\node[above,font=\small] at (2,1.95) {Initial position};
\node[above,font=\small] at (4,1.95) {Target coordinate};
\end{tikzpicture}
\caption{Card 4 starts at position 2. Assigning target coordinate 4 gives
displacement $+2$. The card's label and its initial position differ.}\label{fig:displacement}
\end{figure}

For example, the row $(2,0,4,1,3)$ permits targets without additional turns:
\begin{center}
\begin{tabular}{lrrrrr}\toprule
Initial position $i$&0&1&2&3&4\\
Card label $p(i)$&2&0&4&1&3\\
Target $T_i$&2&0&4&1&3\\
Displacement $u_i$&$+2$&$-1$&$+2$&$-2$&$-1$\\\bottomrule
\end{tabular}
\end{center}
The displacements sum to zero. A swap moves one card one position right
and the other one position left. In the circular model, $\Lop$ moves only
the marker and leaves the card coordinates unchanged.

More generally, the marker may finish at circular position $c$. Card
$p(i)$ must then occupy position $p(i)+c$ modulo $n$. The unrolled targets
satisfy
\[
T_i\equiv p(i)+c\pmod n,
\qquad \sum_i(T_i-i)=0.
\]
The first condition specifies the target modulo a full turn; the second
specifies zero total displacement. Residues alone do not determine the
move count, since different numbers of turns can require different routes.

\section{Constructing a sorting scan}\label{sec:scan}
Fix target coordinates. At the marker, compare the targets of the two
adjacent cards. If the left target exceeds the right target, apply
$\Xop$. Otherwise apply $\Lop$ and advance to the next comparison.
The same operations take place in every periodic copy.

An \textbf{inversion} is a pair in the wrong target order. On a finite
line, the left card should end to the right of the right card. On the
periodic line, pairs from different copies must also be counted.

To obtain a finite count, take initial positions $i<j$ within one period.
For each pair, count the copies of card $j$ that are on the wrong side of
card $i$ relative to their targets. The contribution is
\[
\left|\left\lfloor\frac{T_j-T_i}{n}\right\rfloor\right|.
\]
The floor rounds down to an integer, and the outer bars take the absolute
value. With $n=5$, a target difference of $-2$ gives floor $-1$ and
contribution 1. A difference of 6 also contributes 1: a copy of card $j$
from the preceding turn is on the wrong side of card $i$.

Summing over $i<j$ gives the number of \textbf{periodic inversions}.
Pairs of copies are counted up to a common translation by a multiple of
$n$. Each swap of an inverted adjacent pair decreases this number by one;
a shift of the marker leaves it unchanged.

The scan terminates. If an inversion remains, some adjacent pair is
inverted: otherwise every adjacent target, and hence every sequence of
targets, would be increasing. Within $n$ shifts the marker encounters
such a pair and a swap decreases the nonnegative integer inversion count.
There can be only finitely many decreases.

After the last swap, the targets are increasing along the line. Every
integer target occurs exactly once, since labels are distinct and copies
repeat every $n$ positions. Consecutive targets therefore differ by one;
a missing integer would have no place in the increasing sequence.
Every card's target differs from its current coordinate by the same
constant. The sum of remaining displacements over one period is zero,
so that constant is zero. All cards have reached their targets.
Some final shifts may still be needed to put the marker at the required
start of the increasing row.

The total length is
\[
\moves=\swaps+\shifts.
\]
Both terms matter. Even when swaps are already minimal, the next required
swap may lie just behind the marker and require almost a full turn to
reach.

For the upper bound we choose targets and estimate the scan length.
If a row has no solution of length at most $B$, every scan we construct
must be longer than $B$. These inequalities will restrict the starting row.

\subsection{Why the scan uses no more shifts than another solution}
Fix the targets and compare the scan, which swaps every inverted pair
when it first reaches it, with any other swap schedule for the same targets.

Choose an integer threshold $t$. Call a card small if its target is at
most $t$, and large otherwise. The scan always puts a small card before
a large one when it compares them.

At each boundary, count the small cards to its right. This count is finite:
sufficiently distant copies on the right have targets greater than $t$.
A smaller count means that more small cards have passed to the left.

For two adjacent positions, let $A$ be the number of small cards starting
at the left position, and $C$ the number strictly after the right position.
After ordering the pair, the number starting at the right position is
\[
\max(A-1,C).
\]
If the pair contains zero small cards, the answer is $C$; if it contains
one, that card goes on the left and the answer is again $C$; if it contains
two, the answer is $C+1$. The formula gives all three values.

The function $\max(A-1,C)$ is nondecreasing in both variables. Thus
inequalities between all such counts for two schedules survive the next
comparison. Ordering the pair also gives the smallest possible count at
the boundary inside it. Skipping the swap, or swapping a correctly ordered
pair, cannot produce a smaller count.

Apply this argument successively at every comparison. After any given
number of shifts, the scan has no more small cards to the right of any
boundary than an arbitrary schedule. This holds for every threshold $t$.

If the other schedule has finished, no card to the right of position $i$
has target at most $i$. The same is true for the scan. Each scan card
then has target at least its current position. The remaining displacements
sum to zero, so they all vanish: the scan has also finished.

Consequently, \textbf{for fixed targets the scan uses no more shifts than
any other schedule}. Its swap count is the inversion count, a lower bound
for every schedule. If a final marker $c$ is required, append only the
necessary residual shifts. The total length still does not exceed that
of the other schedule. A lower bound for the scan with fixed targets is
therefore a lower bound for every solution with those targets.

\section{A table of backward-arrow counts}\label{sec:heights}
The following tables are auxiliary calculations. The permitted puzzle
moves remain $\Lop$ and $\Xop$.

Write $\res{a}{n}$ for the residue of $a$ in $\{0,\ldots,n-1\}$; for
example, $\res{-2}{7}=5$ and $\res{9}{7}=2$. For each $x$ in that set, put
\[
q_x(i)=\res{p(i)-x}{n}.
\]
An \textbf{arrow} of $q_x$ is $i\to q_x(i)$. It is \textbf{backward}
if its endpoint is less than its start. Thus $5\to1$ is backward,
whereas $1\to5$ and $i\to i$ are not. A position with $q_x(i)=i$ is a
\textbf{fixed position of the table}. This describes a table entry;
card motion during sorting is counted separately.

Let $H(x)$ be the number of backward arrows in $q_x$, called the table's
\textbf{height}. For example, take
\[
p=(2,0,4,1,6,3,5),\qquad n=7.
\]
Subtracting 2 modulo 7 gives
\[
q_2=(0,5,2,6,4,1,3).
\]
Only $5\to1$ and $6\to3$ are backward, so $H(2)=2$. All seven heights are
\begin{center}
\begin{tabular}{lrrrrrrr}\toprule
Subtracted value $x$&0&1&2&3&4&5&6\\
Height $H(x)$&4&3&2&4&3&2&3\\\bottomrule
\end{tabular}
\end{center}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=6mm]
\draw[arr] (-.6,0)--(7,0) node[right] {$x$};
\draw[arr] (-.6,0)--(-.6,5) node[above] {$H(x)$};
\foreach \h [count=\i from 0] in {4,3,2,4,3,2,3}{
 \filldraw[fill=blue!15,draw=lxblue] (\i-.3,0) rectangle (\i+.3,\h);
 \node[above,font=\small] at (\i,\h) {\h};
 \node[below,font=\small] at (\i,0) {\i};}
\draw[dashed,lxorange,thick] (-.5,3)--(6.5,3);
\node[anchor=west,font=\small] at (6.6,3) {mean 3};
\end{tikzpicture}
\caption{Heights for one row of seven cards. Two heights are 2 and two are
4; the mean, marked by the dashed line, is 3.}\label{fig:heights}
\end{figure}

The original table $q_0=p$ need not be the table with zero in its first
position. Here $H(0)=4$, whereas $p(0)=2$ and $q_2$ begins with zero and
has height 2.

We call $p_0=p(0)$ the \textbf{initial offset}, and $H(p_0)$ the
\textbf{initial height}: it is the height of the table whose first entry
is zero. The original row itself has height $H(0)$. This example illustrates
the calculation and is not assumed to be a counterexample.

\section{Counting heights, swaps, and shifts}\label{sec:counts}
\textbf{Rule 1: the sum of all heights is constant.}
For a fixed position $i$, the value $\res{p(i)-x}{n}$ runs through every
residue once as $x$ does. Exactly $i$ of those values are less than $i$.
Thus the arrow starting at $i$ is backward in exactly $i$ tables. Summing,
\[
H(0)+H(1)+\cdots+H(n-1)
=0+1+\cdots+(n-1)=\frac{n(n-1)}2.
\]
In the seven-card example the sum is $4+3+2+4+3+2+3=21$.

\textbf{Rule 2: height decreases by at most one in a single step.}
The \textbf{offset of position $i$} is $\res{p(i)-i}{n}$. For instance,
the arrow $8\to2$ for $n=11$ has offset $\res{2-8}{11}=5$.
An offset $x$ occurs at $i$ exactly when $q_x(i)=i$. Let $f(x)$ be its
number of occurrences.

Passing from $x$ to $x+1$ decreases every table entry by one modulo $n$.
A fixed arrow $i\to i$ with $i>0$ becomes backward. The arrow ending at 0,
if it starts at a positive position, ceases to be backward when its end
wraps to $n-1$. If 0 is at position 0, both changes are absent: $0\to0$
does not become backward, and no backward arrow ending at 0 disappears.
In either case,
\[
H(x+1)=H(x)+f(x)-1.
\]
The index is cyclic. Since $f(x)\ge0$, the decrease is at most one.
Two consequences will be used:
\begin{enumerate}
\item An absent offset has $f(x)=0$, so the next height is one lower.
\item A minimum height occurs at an offset that is present; otherwise
      the next height would be lower than the minimum.
\end{enumerate}

The same rule can be summed over consecutive columns. If $k$ is subtracted
modulo $n$ from every entry of a table $q$, let $N_k$ count its relative
offsets $\res{q(i)-i}{n}$ that are less than $k$. Then
\[
\text{new height}=\text{old height}+N_k-k.
\]
In particular, equal heights imply $N_k=k$.
For $q_2=(0,5,2,6,4,1,3)$, the relative offsets are
$(0,4,0,3,0,3,4)$. Three are below 2, so subtracting another 2 changes
the height from 2 to $2+3-2=3$, taking $H(2)$ to $H(4)$.

For an offset $x$, its \textbf{backward gap} is $g=\res{-x}{n}$.
This is $n-x$ for $x>0$ and 0 for $x=0$. With $n=7$, offset 5 has gap 2.

\subsection{From table height to a swap bound}
Fix a table $q$ of height $H$. At position $i$, first choose the forward
target $q(i)$ if $q(i)\ge i$, and $q(i)+n$ otherwise. Then decrease
every target by $H$.

The added turns sum to $nH$, and decreasing $n$ targets by $H$ subtracts
$nH$. The resulting displacements are balanced and lie between $-H$ and
$n-H-1$. We prove the following bound on the inversion, hence swap, count:
\[
\boxed{I\le H(n-H-1).}
\]
Let $V$ be the ordinary inversion count of $q$, and let $A$ be the sum of
backward-arrow lengths $i-q(i)$ over $q(i)<i$. The quantity $2A$ is
Spearman's footrule; comparisons between that statistic and inversion
count were studied by Diaconis and Graham~\cite{diaconisgraham1977}.
We give the bound needed here explicitly. First,
\[
I=H(n-H)+V-2A.
\]
Partition the positions into backward and other positions. There are
$H(n-H)$ pairs between the classes. Moving backward targets to the next
turn changes each such pair's contribution by one: up if the pair was
not an ordinary inversion, down if it was. Pairs within a class are
unchanged.

There are exactly $A$ inversions between the classes. To see this, for
each backward position $i$, subtract the number of later values less
than $q(i)$ from the number of earlier values greater than $q(i)$.
The difference is $i-q(i)$, since exactly $q(i)$ values are less than
$q(i)$. Sum over backward positions. An inversion between two backward
positions cancels, appearing once with each sign. A later nonbackward
position $j$ satisfies $q(j)\ge j>i>q(i)$ and contributes no negative
term. The remaining terms are exactly the between-class inversions.
This proves the identity for $I$.

Next we show $V\le2A-H$. Temporarily allow swaps of arbitrary positions
in the finite row, solely to count $V$. These are not additional puzzle
moves. Until the row is increasing, find $i<j$ with $q(i)\ge j$ and
$q(j)\le i$. Such a pair exists: take the rightmost $i$ with $q(i)>i$
and follow the values starting at $q(i)$. To the right of $i$, arrows
cannot go forward. A fixed position cannot occur along this path, since
it would already receive an arrow from a distinct position, contradicting
injectivity. The path decreases until it reaches a number at most $i$;
its last position before that step can serve as $j$.

Swapping positions $i,j$ brings both cards toward their labelled positions
and decreases $A$ by exactly $j-i$. Repeat until the row is increasing.
If there are $k$ swaps, their distances sum to the original $A$.
A swap at distance $r$ can be implemented with $2r-1$ adjacent swaps,
by carrying one card across and restoring the intermediate cards.
Thus the construction uses $2A-k$ adjacent swaps. Since their minimum
number is $V$, we have $V\le2A-k$.

Each chosen swap decreases the number of backward positions by at most
one. That number starts at $H$ and ends at zero, so $k\ge H$. Hence
$V\le2A-H$, and substitution gives
\[
I\le H(n-H)+(2A-H)-2A=H(n-H-1).
\]
Define the nonnegative \textbf{reserve}
\[
S=H(n-H-1)-I\ge0.
\]
A scan with $\Lambda$ shifts has total length
$H(n-H-1)+\Lambda-S$.

\subsection{What a card's backward-swap count means}
For the card initially at $i$, count the cards to its left on the unrolled
line whose targets exceed $T_i$, including copies from preceding turns.
Call them its \textbf{backward predecessors}, and write their number as
$b_i$. During the scan, the card must let each predecessor pass by moving
one position left. Thus $b_i$ counts its necessary backward swaps and is
also called its \textbf{depth}. Depth differs from displacement, since
the card may also take part in rightward swaps.

A displacement table is \textbf{balanced} if its entries sum to zero.
For a balanced table with $u_i\ge-H$ for every $i$, all depths satisfy
$b_i\le H$. This can be proved without analysing a complete route.
Choose a card of maximum depth. If it has a forward crossing with another
card, the other card has strictly greater depth: every larger target
that the first card must let pass also exceeds the smaller target of the
other card, and the first card itself supplies an additional predecessor.
This contradicts maximality. The chosen card therefore has no forward
crossings. Its displacement is minus its depth, and the lower bound on
displacement bounds that depth by $H$. All other depths are no larger.

For the targets constructed from a table of height $H$, the lower
displacement bound is exactly $-H$. Depth $H$ occurs precisely at the
fixed positions of $q$. A card of depth $H$ has no forward crossings and
therefore displacement $-H$, which in this construction corresponds to
a fixed position. Conversely, displacement $-H$ requires at least $H$
backward swaps, and more than $H$ are impossible.

A fixed position here means $q(i)=i$ in the auxiliary table. The card
starting there is assigned displacement $-H$ during the scan.
The completion estimates distinguish depths $H$, $H-1$, and smaller
depths. Encountering the third kind early saves a turn: in Estimate 2
below, $H$ is replaced by $H-1$.

\subsection{How many shifts the swap queue requires}
After the first sweep, the front card has the greatest target among those
seen. It has no backward predecessors, so its depth is zero. The other
cards form a queue of $n-1$ positions.

Suppose the next card has depth $b$. If $b>0$, a swap decreases that depth
by one and moves the zero-depth card one position forward. After $\Lop$,
the front depth is zero again and the processed card goes to the back
of the queue. If $b=0$, no swap is needed.

Each shift processes one queue position. A card of depth $b$ visits the
front of the queue $b$ times, with $n-1$ shifts between visits. If its
initial position after the zero-depth front is $i$, its last swap occurs
no later than shift
\[
i-1+(n-1)(b-1).
\]
The maximum of these quantities over positive depths bounds completion
of the whole queue.

During the first sweep, a card moved left by a comparison loses one unit
of depth. If the next target is a new maximum, the old maximum enters
the queue with depth equal to the least depth in the prefix already seen.
The same comparison count will be used for the initial delay in
Section~\ref{sec:lower-shifts}.

We use two consequences.

\textbf{Estimate 1.} If the front depth is less than $H$ and all depths
are at most $H$, the scan finishes by shift $H(n-1)-1$. After the first
sweep, every queue depth is at most $H-1$; substitute that bound in the
last-swap formula.

\textbf{Estimate 2.} Suppose the front depth is less than $H$, all
positions of depth $H$ are at most $a$, and some position between 0 and
$k$ has depth less than $H-1$. Then completion occurs by shift
\[
(H-1)(n-1)+\max(a,k)-1.
\]
After the first sweep, depth $H-1$ can remain only on a former depth-$H$
card or on the card that carried the maximum until the first depth below
$H-1$ appeared. The former depth-$H$ cards started at positions at most $a$;
the card that carried the maximum started at a position at most $k$. Every other depth is at most $H-2$, so the queue formula gives
the estimate.

The last swap may precede the required final marker. To finish at residue
$c$, append the necessary shifts. The completion times below are always
rounded up to a number with the required residue.

\subsection{An arrow of almost maximum depth}
Let $q$ have height $H$, and let a card at $i$ have depth $H-1$ and
relative offset $r$. Its displacement is $r-H$. Displacement equals
rightward swaps minus leftward swaps, so its number of rightward swaps is
\[
r-H+(H-1)=r-1.
\]
At each such swap, a smaller-target card moves left. That card has greater
depth, hence depth $H$, and its initial position is fixed in $q$.
All these fixed positions lie on the open circular arc from $i$ to
$q(i)$. That arc has $r-1$ positions, exactly the number of rightward
swaps. A pair contributes at most one such crossing because all
displacements lie in a band of width less than $n$. Therefore
\textbf{every position passed over by an arrow of depth $H-1$ is fixed}.

Suppose every depth in an initial segment is at least $H-1$, with
$q(0)\ne0$ and $H\ge2$. Every nonfixed arrow in that segment goes
forward. Indeed, a backward arrow with nonzero endpoint would pass
through position 0 along its circular arc and require $q(0)=0$.
A backward arrow ending at 0 would require all subsequent positions to
be fixed. Any earlier backward arrow would then also have to end at 0,
contradicting distinct endpoints. Only one backward arrow would remain,
contrary to $H\ge2$.

\subsection{How many initial positions can be fixed}
Let $U$ count unit backward arrows $i\to i-1$ in $q$. Retain the notation
$A$ for total backward length and $V$ for ordinary inversions.
Add one modulo $n$ to every entry, and let $j$ be the original position
of label $n-1$. Direct counting gives
\[
A'=A+j-H,\qquad V'=V+2j-(n-1),\qquad H'\ge H-U.
\]
For $A$, each length changes by one and the single label $n-1$ wraps.
For $V$, that label loses $n-1-j$ inversions and gains $j$.
A backward arrow can cease to be backward only if its length was one,
which gives the last inequality.

Use $V'+H'\le2A'$, proved above. Substitution cancels $j$ and yields
\[
3H\le n-1+2A-V+U.
\]
At a minimum height, $U\le1$. The neighbouring-height formula shows
that the frequency of the preceding offset is at most one; every unit
backward arrow has that offset.

If the first $r$ positions are fixed, remove them and renumber the others
from zero. The quantities $H,A,V,U$ are unchanged, and the row length
becomes $n-r$. Since $S=2A-V-H$, we obtain
\[
\boxed{r\le n-2H+S.}
\]
There is a related bound for a prefix of almost maximum depth. If its
first $r$ depths are at least $H-1$ and $q(0)\ne0$, then (assuming also $H\geq 2$)
\[
\boxed{r\le n-2H+S+1.}
\]
To prove it, follow arrows starting at 0. Each goes forward and passes
over fixed positions only. Replace consecutive links $0\to b\to q(b)$
by $0\to q(b)$ and make $b$ fixed. The quantities $A,H,U$ are unchanged,
while $V$ increases by one: changes involving intermediate fixed
positions cancel, leaving the pair of link endpoints. Thus $2A-V$
does not increase.

Repeat until positions $1,\ldots,r-1$ are fixed. Move the origin from
0 to 1, changing position numbers and labels together. The quantities
$H$ and $2A-V$ are unchanged. The number of unit backward arrows cannot
increase except possibly through an arrow from 0 to $n-1$. Such an
arrow would pass over all intermediate positions and, together with the
backward arrow ending at 0, give height at most one. The hypothesis
$H\ge2$ excludes it.

There are now $r-1$ fixed initial positions, so the preceding count gives
the second bound. In particular, a depth below $H-1$ occurs by position
$n-2H+S+1$.

\subsection{Which minimum heights remain}
In this subsection $H$ is the minimum height, so $H\le(n-1)/2$.
An offset attaining that height will be called a \textbf{minimum offset}:
its height is minimum, not necessarily its numerical value.

If $H>0$, the first backward position is at most $n-H$, since $H$
backward positions must fit in the remaining row. A backward position
has depth below $H$. Move the marker there, run the scan, and finish at
the required start. Estimate 1 and the swap bound give at most
\[
H(n-H-1)+(H+2)(n-1)-H
\]
moves. If $n=2H+5+s$ with $s\ge0$, the difference between
$\frac34 n^2-2n$ and this bound is
\[
Hs+\frac{3s^2+14s+3}{4}>0.
\]
Thus $n\ge2H+5$ already admits a route within the required bound.
If $H=0$, the auxiliary table is increasing and at most $n-1$ shifts
suffice.

For even $n$, we must also exclude $n=2H+4$. Let $g$ be the gap of the
chosen offset. Allowing one extra turn, the scan finishes at shift
$H(n-1)+n+g$, giving the total bound
\[
\frac34 n^2-2n+g-S.
\]
A counterexample therefore requires $g\ge S+4$. If some position
$i\le g+1$ has depth below $H$, start there and finish at
$H(n-1)+g$ shifts; the length is then less than $B$.
Consequently positions $0,\ldots,g$ must all be fixed. The fixed-prefix
bound gives $g+1\le n-2H+S=4+S$, or $g\le S+3$, a contradiction.

For even $n=2m$, only $H=m-1$ remains. For odd $n=2m+1$, the possibilities
are $H=m-1$ and $H=m$. In the latter case the minimum equals the mean,
so all heights are equal. We handle it next.

\subsection{Odd size with all heights equal}
Let $n=2m+1$, $m\ge3$, and suppose every height equals $m$.
The neighbouring-height rule gives $f(x)=1$ for every $x$: all offsets
are distinct. Each auxiliary table has one fixed position, $m$ backward
arrows, and $m$ forward arrows.

There is a forward arrow starting at $a>0$ with length at least $m-2$
and gap at least 3. Otherwise the $m$ distinct forward lengths could
only come from the following possibilities:
\begin{itemize}
\item lengths $1,\ldots,m-3$, at most $m-3$ choices;
\item length $n-2$, at most one choice;
\item an arrow starting at 0, at most one choice.
\end{itemize}
Length $n-1$ can occur only from 0 and is already included. This gives
at most $m-1$ choices, a contradiction. The chosen arrow has
$3\le g\le m+3$.

In its table, $q(0)\ne0$. An arrow of depth $m-1$ passes over fixed
positions only. As there is just one fixed position, its offset is at
most 2. Offsets 0, 1, 2 each occur once, so at most three cards have
depth at least $m-1$. Among the first $g+1\ge4$ positions there is a
depth below $m-1$. Estimate 2 gives at most
\[
m^2-S+2m(m-1)+g-1\le3m^2-m+2-S
\]
moves. If $S\ge1$, the required bound follows. It remains to treat $S=0$.

We show that zero reserve makes the starting row a circular reflection.
The equality $S=0$ means $V=2A-m$. The arbitrary-swap construction above
gave $V\le2A-k$ and $k\ge m$, so $k=m$.

Decompose the arrows of $q$ into cycles. Swapping two positions either
joins two cycles or splits one cycle in two, changing the number of
cycles by one. Sorting therefore takes at least the number of positions
minus the number of cycles. Every nontrivial cycle has at least one
forward arrow, so the number of backward arrows is no larger than that
same difference.

There is one fixed position and $2m$ nonfixed positions. The equality
$k=m$ leaves exactly $m$ nontrivial cycles. Each contains at least two
positions, so all are transpositions.

Draw these pairs as arcs above the row. For $a<b<c<d$, their contributions
relative to the sum for the individual pairs are
\begin{center}
\begin{tabular}{lc}\toprule
Pairs&Correction to the inversion count\\\midrule
$(a,b)$ and $(c,d)$&0\\
$(a,d)$ and $(b,c)$&0\\
$(a,c)$ and $(b,d)$&$-2$\\\bottomrule
\end{tabular}
\end{center}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=7mm,y=10mm]
\foreach \s/\name/\corr in {0/Separate/0,5.6/Nested/0,11.2/Crossing/{-2}}{
 \begin{scope}[shift={(\s,0)}]
 \foreach \i in {0,...,3}{\fill (\i,0) circle (1.4pt);\node[below,font=\scriptsize] at (\i,0){\i};}
 \node[font=\small] at (1.5,1.45){\name};
 \node[font=\small] at (1.5,-.7){Correction $\corr$};
 \end{scope}}
\draw[lxblue,thick] (0,0) to[bend left=55] (1,0);
\draw[lxorange,thick] (2,0) to[bend left=55] (3,0);
\draw[lxblue,thick] (5.6,0) to[bend left=55] (8.6,0);
\draw[lxorange,thick] (6.6,0) to[bend left=55] (7.6,0);
\draw[lxblue,thick] (11.2,0) to[bend left=55] (13.2,0);
\draw[lxorange,thick] (12.2,0) to[bend left=55] (14.2,0);
\end{tikzpicture}
\caption{Separate and nested pairs contribute no correction. Crossing
pairs reduce the sum of the individual inversion counts by 2.}\label{fig:arcs}
\end{figure}

Comparing the four endpoint values proves the table. For all pairs,
\[
V=2A-m-2\cdot\text{number of crossing pairs of arcs}.
\]
Thus $V=2A-m$ excludes crossings.

Cut the circle at its unique fixed position. The remaining positions are
joined by noncrossing arcs. If there were two separate groups of nested
arcs, each group would contain an innermost arc between adjacent
positions. Those two pairs would have the same offset 1, contradicting
distinct offsets. The same argument excludes branching within a group.
All arcs are therefore nested. The first position after the cut is paired
with the last, the second with the next-to-last, and so on. Restoring the
original labels gives a reflection $p(i)=\res{r-i}{n}$ for some $r$.

For a reflection, find a forward arrow of length at least $m-1$ with gap
between 3 and $m+2$. The following starting position $a$ works:
\begin{center}
\begin{tabular}{lc}\toprule
Value of $r$&Choice of $a$\\\midrule
$r\ge m+1$&1\\
$r=m$&$m+1$\\
$r=0$&2\\
$1\le r\le m-1$&$r+1$\\\bottomrule
\end{tabular}
\end{center}
Substitution in $p(a)=\res{r-a}{n}$ verifies both conditions. The scan bound is
\[
m^2+2m(m-1)+(m+2)-1=3m^2-m+1.
\]
Equal heights thus also satisfy the odd bound. Any odd counterexample
must have minimum height $h=m-1$, hence $n=2h+3$.

\subsection{Finishing a scan at a minimum-height table}
Let $n=2H+2+e$, where $e\in\{0,1\}$. Choose a minimum offset $x$ distinct
from the initial offset, and let $a$ be its last occurrence. Put
$g=\res{-x}{n}$ and $F=a+\res{-p(a)}{n}$. The terms in $F$ account for
the chosen position and the final shifts to the required marker.
Only $F=g$ and $F=n+g$ are possible.

If some position $k\le F$ has depth below $H-1$, Estimate 2 permits
completion at
\[
(H-1)(n-1)+F-1
\]
shifts. This number has the required final residue $g-H$.

First suppose $F=g$. Every fixed position is at most $a\le g$.
Start at a depth below $H$ no later than $g+1$, and finish at
$H(n-1)+g$ shifts. The total is at most $B$ whenever
\[
g-S\le2+e(H+1).
\]
If this fails, the prefix bound supplies a depth below $H-1$ by $g$.
Use the shorter deadline $(H-1)(n-1)+g-1$. Since $g<n$, the deadline
together with the swap bound again gives the desired length.

Thus a last-occurrence arrow $a\to p(a)$ that goes forward or ends at 0
already gives a solution of length at most $B$: these are exactly the
arrows for which $F=g$.

If $F=n+g$, a depth below $H-1$ occurs before $F$, since one exists among
the $n$ positions. The length is at most $I+H(n-1)+g$, so the same
condition $g-S\le2+e(H+1)$ suffices.

We obtain a restriction on a counterexample: a minimum offset distinct
from the initial one has a backward last-occurrence arrow with nonzero
endpoint. Its gap is greater than 2 for even $n$, or greater than $H+3$
for odd $n$.

\section{Even size: incompatible values of the second card}\label{sec:even-upper}
Let $n\ge6$ be even and put
\[
B=\frac34 n^2-2n+3.
\]
Assume a row $p$ cannot be sorted in $B$ moves or fewer; call it a
\textbf{counterexample}. We shall prove the following lemma.

\begin{quote}
\textbf{First-two-cards lemma.} If a row of even size has no solution of
length at most $B$, its first card is 0 and its second card is $n-1$.
\end{quote}
First apply the lemma. Define the reflection $J(i)=\res{1-i}{n}$, which
exchanges 0 and 1. For $n=6$,
\begin{center}
\begin{tabular}{lrrrrrr}\toprule
$i$&0&1&2&3&4&5\\
$J(i)$&1&0&5&4&3&2\\\bottomrule
\end{tabular}
\end{center}
The inverse permutation $p^{-1}$ specifies where a labelled card stands;
for example, $p^{-1}(1)$ is the position of card 1. Form the new row
\[
q(i)=J\bigl(p^{-1}(J(i))\bigr).
\]
The minimum solution lengths for $p$ and $q$ are equal. Invert a sequence
of operations: reverse their order, replace $\Lop$ by a backward shift,
and leave $\Xop$ unchanged. Then reflect by $J$. Reflection reverses
shift direction, turning the backward shift into the allowed $\Lop$.
It exchanges positions 0 and 1, so $\Xop$ remains the same swap.
The sequence length is unchanged. Applying the transformation twice
returns to the original row, so it works in both directions.

The row $q$ is also a counterexample, and the lemma gives $q(0)=0$.
Since $J(0)=1$,
\[
q(0)=J\bigl(p^{-1}(1)\bigr)=0.
\]
Only 1 is mapped to 0 by $J$, so $p^{-1}(1)=1$, or $p(1)=1$.
But the lemma for $p$ gives $p(1)=n-1$. These values differ for $n\ge6$,
which is impossible at one position. The lemma therefore proves the even
upper bound. With six cards, it would require the second card to be both
1 and 5.

\subsection{Why the first card must be zero}
We now prove the lemma using the height tables. Let $h$ be the minimum
height. The scan estimates leave only
\[
n=2h+2.
\]
Let $M$ be the set of minimum offsets. For a counterexample, $|M|\le h+1$;
if the initial offset $p(0)$ is not minimum, this improves to $|M|\le h$.
Here is the arrow count underlying these bounds.

A minimum offset distinct from 0 and $p(0)$ must be represented by a
backward arrow with nonzero endpoint; otherwise the scan ending at its
last occurrence is already short enough. Choose the largest minimum
offset $t$. Every backward arrow with smaller offset stays backward
when $t$ is subtracted from the labels. If $t\ne p(0)$, there is also
a backward arrow ending at 0, starting at the position of card $t$.

Indeed, a backward arrow $i\to p(i)$ with smaller offset satisfies
\[
n+p(i)-i<t.
\]
Thus $p(i)<t$, and its new endpoint is $n+p(i)-t<i$. The additional
arrow ending at 0 was not counted: its original endpoint is $t$.

The minimum-height table has only $h$ backward arrows. Count $t$ itself
separately and, when necessary, also the initial offset. This gives at
most $h+1$ minimum offsets; if the initial offset is not minimum, the
latter exception disappears and the bound is $h$. If 0 is minimum,
use the original table for the same count: count offset 0 separately
and omit the arrow ending at 0 from the other representatives.

The mean height is $h+\tfrac12$, so the total excess above $h$ is
$h+1$. There are at least $h+1$ nonminimum columns, each exceeding $h$
by at least one. Hence there are exactly $h+1$ of each kind and every
nonminimum height is $h+1$. We have proved:
\begin{itemize}
\item exactly $h+1$ offsets have height $h$;
\item exactly $h+1$ offsets have height $h+1$;
\item the initial offset has height $h$, since otherwise there would be
      at most $h$ minimum columns.
\end{itemize}
A present offset of height $h+1$ occurs exactly once: two occurrences
would make the next height at least $h+2$.

Every original backward arrow with nonzero endpoint must have a minimum
offset. Suppose one at position $k$ did not. Remove $k$ from the possible
representatives of minimum offsets, and also remove the position of card
0 if it is backward. The remaining count is
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xccc@{}}\toprule
Case&Backward positions&Exceptions&Total\\\midrule
$p(0)=0$&at most $h-1$&0 only&at most $h$\\
$p(0)\ne0$, offset 0 minimum&at most $h-2$&0 and $p(0)$&at most $h$\\
$p(0)\ne0$, offset 0 not minimum&at most $h-1$&$p(0)$ only&at most $h$\\\bottomrule
\end{tabularx}
\end{center}
In the first two cases the original height is $h$. In the third it is
at most $h+1$ and two distinct backward positions were removed.
This leaves at most $h$ representatives for $h+1$ minimum offsets,
a contradiction.

Consider offset $n-2$, whose gap is 2. A minimum height with gap 1 or 2
would give a solution of length at most $B$. For noninitial offsets this
was proved in Section~\ref{sec:counts}. For an initial offset there are
at most two fixed positions, since otherwise the next height would
exceed $h+1$. A depth below $h$ then occurs by position 2 and Estimate 1
again gives a short enough route. Consequently $H(n-2)=h+1$.
Offset $n-2$ is present; otherwise $H(n-1)$ would be minimum with gap 1.

Let $b$ be its unique occurrence. Its original arrow goes forward or
ends at 0, since backward arrows with nonzero endpoint have minimum
offsets.

Suppose $p(0)\ne0$. The initial offset is minimum and therefore is
neither $n-1$ nor $n-2$, so $1\le p(0)\le n-3$. The table for offset
$n-2$ adds 2 to the labels. Its first arrow ends at $p(0)+2\ge3$, and
it has only one fixed position, $b$.

An arrow of depth $H-1$ passes over fixed positions only. The first
arrow would pass over positions 1 and 2 and require at least two fixed
positions. Thus the first card has depth at least two below the maximum.
This saves a turn. At height $h+1$ and gap 2, the route has at most
\[
h(h+1)+h(2h+1)+1=3h^2+2h+1
\]
moves. The required bound for $n=2h+2$ is $3h^2+2h+2$, so this is a
contradiction. Therefore $p(0)=0$.

\subsection{Why the second card must be \texorpdfstring{$n-1$}{n-1}}
Return to position $b$ of offset $n-2$. Its arrow cannot end at 0:
card 0 is already at position 0 and $b\ne0$. Hence $b<p(b)$ and
\[
n+b-p(b)=2.
\]
Since $b\ge1$ and $p(b)\le n-1$, this requires $b=1$ and $p(b)=n-1$.
The first two cards are indeed $0,n-1$, completing the lemma.

\section{Restrictions on an odd counterexample}\label{sec:odd-structure}
Let $n\ge7$ be odd. Suppose a row $p$ has no solution of length at most
\[
\frac34 n^2-2n+\frac94.
\]
Let $h$ be the minimum height. The \textbf{last occurrence} of an offset
is its greatest position index in the original row. For an offset $x$,
write $g(x)=\res{-x}{n}$ for its backward gap. Thus $g(x)=n-x$ for $x>0$
and $g(0)=0$. For an arrow $i\to p(i)$ this is the forward circular
distance from its endpoint $p(i)$ back to its start $i$.

The scan restrictions can be collected as follows.
\begin{quote}
\textbf{Odd-counterexample lemma.} A counterexample satisfies all of the
following conditions.
\begin{enumerate}[label=\textbf{\Alph*.},leftmargin=*]
\item \textbf{Three heights.} We have $n=2h+3$, $h\ge2$, and every height
      is $h$, $h+1$, or $h+2$.
\item \textbf{The initial card.} We have $p(0)=n-d$ with $d=1$ or 2,
      and $H(p(0))=h+1$. Every present offset of height $h+1$ with
      positive gap has gap at least $d$.
\item \textbf{Minimum height.} If $H(x)=h$, then $g(x)>h+3$.
      At the last occurrence $i$ of $x$, the original arrow satisfies
      $0<p(i)<i$.
\item \textbf{One exceptional offset.} Consider a present offset
      $x\ne p(0)$ with $H(x)=h+1$ and $1\le g(x)\le h+3$. If its
      last-occurrence arrow goes forward or ends at 0, then $x$ equals
      a single value $z$.

      Such a $z$ exists. For some occurrence $j$ of $z$, put $g=g(z)$
      and $k=q_z(0)$. Then
      \[
      0<k<j\le g\le4,\qquad k=g-d.
      \]
      The original arrow at $j$ goes forward or ends at 0.
\end{enumerate}
\end{quote}
We prove the lemma from the absence of a route of length at most $B$.
Sections~\ref{sec:selected} and~\ref{sec:window} will then use A--D to
bound one and the same count $N$ both above by $h$ and below by $h+1$.

\subsection{Why at most one offset is exceptional}
Suppose two distinct exceptional offsets have positive gaps
$1\le V<G\le h+3$. Both tables have height $H=h+1$ and a nonzero
first entry.

Take the table $q$ of gap $G$. All its fixed positions are at most $G$:
its last fixed position $a$ satisfies $a\le G$. If a depth below $H-1$
occurred between 0 and $G$, Estimate 2 would give at most
\[
H(n-H-1)+(H-1)(n-1)+G-1\le3h^2+5h+3
\]
moves, the required odd bound for $n=2h+3$. All those depths are
therefore at least $H-1$. Their nonfixed arrows go forward and pass
over fixed positions only.

Put $t=G-V>0$. Subtracting $t$ from the entries of $q$ gives the table
of gap $V$ with the same height, so exactly $t$ relative offsets of $q$
are below $t$.

For each $i\in\{V+1,\ldots,G\}$, its arrow cannot end after $G+1$;
otherwise position $G+1$ would have to be fixed. Its offset is therefore at most
\[
G+1-i\le G-V=t.
\]
Equality is impossible, since it would make $i$
fixed in the gap-$V$ table, whose last fixed position is at most $V$.
All $t$ positions $V+1,\ldots,G$ therefore have offsets below $t$,
and they exhaust all such offsets.

The offset at 0 is at least $t$ and cannot equal $t$, since the other
table also has a nonzero first entry. The first arrow ends after $t$,
hence at least at 2, making position 1 fixed. Its offset is zero, below
$t$, but $1\le V$ excludes it from the $t$ positions already counted.
This contradiction proves uniqueness.

\subsection{A preliminary window count without a height bound}
For now, heights may exceed $h+2$. Call a column high if its height is
at least $h+2$. Let $P$ count high columns, $Z$ count minimum columns,
and $E$ be the sum of the excesses above $h+2$. The total-height identity
gives
\[
Z=P+E.
\]
The minimum-offset count from Section~\ref{sec:even-upper} gives
$Z\le h+1$. That count used minimum-height scan bounds and did not
depend on parity.

Let $W$ be the window of offsets with gaps from 1 to $h+3$; it has
$h+3$ elements. A minimum offset in this window can only be the initial
offset $p_0=p(0)$, since all other short minimum gaps have been excluded.

If $p_0$ is minimum and belongs to the window, let its gap be $d$ and
its frequency be $F$. If $F\le d+1$, a depth below $h$ would appear
by $d+1$ and a scan would fit within $B$. Thus $F\ge d+2$.
On passing from $p_0$ to offset 0, at least $F$ zero relative offsets
are counted and $d$ is subtracted, so $H(0)\ge h+2$.

Thus the minimum-offset set can meet the window only in $p_0$.
At the same time, the high column at offset 0 lies outside their union.
The overlap on the left of a count can be cancelled against this extra
high column on the right.

An offset in the window falls into one of the following categories:
\begin{enumerate}
\item height at least $h+2$;
\item the initial offset $p_0$;
\item the preceding offset $p_0-1$ modulo $n$, when the initial height
      is minimum;
\item the unique exceptional offset $z$ of height $h+1$, if it exists;
\item a backward arrow with nonzero endpoint and height $h+1$.
\end{enumerate}
To check completeness, a minimum height must be $p_0$. For a present
offset of height $h+1$, take its last occurrence. It is initial,
exceptional if the arrow goes forward or ends at 0, or in the last
category. An absent offset has next height one lower, hence minimum.
The next gap lies between 0 and $h+2$, so the next offset is $p_0$ and
the absent one is $p_0-1$.

Define three events:
\begin{itemize}
\item $T$: the initial height is minimum, or is $h+1$ with positive
      initial gap in the window;
\item $K$: the initial height is minimum and $p_0-1$ belongs to the window;
\item $Q$: an exceptional offset exists, and another offset of the same
      height $h+1$ has a smaller positive gap.
\end{itemize}
An event has indicator 1 when it holds and 0 otherwise. We claim
\[
\boxed{E+2\le\ind{T}+\ind{K}+\ind{Q}.}
\]
First suppose a present height-$(h+1)$ offset lies in the window.
Choose one with smallest positive gap and call its offset $t$.
Every other window offset of that height is numerically less than $t$.
Noninitial minimum offsets are also less than $t$, since their gaps
exceed the entire window.

Select backward arrows whose offsets are below $t$. They remain
backward after subtracting $t$. If $t\ne p_0$, the new table also has
a backward arrow ending at 0. Hence at most $h+1-\delta$ arrows were
selected, where $\delta=1$ if $t\ne p_0$ and $\delta=0$ otherwise.

Count $t$ separately. Together with the initial offset, it requires at
most $\ind{T}+\delta$ places; a coincident $t=p_0$ needs no second place.
The preceding offset requires at most $\ind{K}$ places. The exceptional
offset needs an additional place only if its gap exceeds the smallest
chosen gap, which is exactly event $Q$; at equality it is already $t$.
Including the overlap cancellation gives
\[
Z+h+3\le P+(h+1-\delta)
 +(\ind{T}+\delta)+\ind{K}+\ind{Q}.
\]
Use $Z-P=E$ to obtain the claim.

If no present height-$(h+1)$ offset lies in the window, high columns and
the initial and preceding offsets cover the window. Then
$h+3\le P+\ind{T}+\ind{K}$. Since $P=Z-E\le h+1-E$, the same claim
follows, with $Q$ absent.

\subsection{Excluding heights above \texorpdfstring{$h+2$}{h+2}}
The preliminary bound gives $E\le1$. If $E>0$, then $E=1$ and all
three events $T,K,Q$ hold. In particular, the initial height is minimum
and its gap $d$ lies between 0 and $h+3$. Gap 0 means $p_0=0$.
We show that under these conditions $E=0$.

Take threshold $t=p_0-1$ modulo $n$. If $d>0$, the absence of a short
scan gives $F\ge d+2$, where $F$ is the frequency of $p_0$.
Since every height is at most $h+3$, the next-height formula gives
$F\le4$, hence $d\le2$.

The height at $t$ is at most $h+1$, since the next column is the initial
minimum $h$. It cannot be $h$: it is noninitial and has gap
$d+1\le3$, whereas noninitial minimum gaps exceed $h+3$. Thus
$H(t)=h+1$, and $t$ is absent.

Every present height-$(h+1)$ offset is strictly below $t$. Indeed, between
$p_0$ and the end of the scale there are fewer than $d$ offsets.
Passing to any of them counts at least $F$ offsets and subtracts fewer
than $d$, giving height at least $h+3$. The offset $p_0$ has height $h$,
and $t$ is absent. If $d=0$, take $t=n-1$; the neighbouring-height
argument again gives height $h+1$ and absence, and all present offsets
are below $t$ numerically.

Repeat the window count at this threshold. At most $h$ selected backward
arrows have offsets below $t$, since the height-$(h+1)$ table also has
an arrow ending at 0. Count $p_0$, $t$, and a possible exceptional $z$
separately, with the same high-column cancellation. Then
\[
Z+h+3\le P+h+2+\ind{z\text{ exists}},
\]
so $E+1\le\ind{z\text{ exists}}\le1$. This gives $E=0$, contradicting
$E=1$. The only possible heights are $h,h+1,h+2$.

\subsection{Geometry of an exceptional table}
For an exceptional table $q=q_z$, let $F$ be its number of fixed
positions, $g$ its gap, and $k=q(0)$. Its height is $h+1$, so
\[
H(z+1)=h+1+F-1=h+F.
\]
The maximum height $h+2$ gives $F\le2$. At least one fixed position
exists, namely the last occurrence $j$ of $z$, so $1\le F\le2$.

A depth below $h$ by position $g$ would give a short scan by Estimate 2.
Thus every depth in $0,\ldots,g$ is at least $h=H-1$.
A depth-$(H-1)$ arrow contains as many fixed positions as its offset
minus one, so that offset is at most $F+1$. Depth-$H$ cards are fixed
and have offset zero. All these prefix offsets are therefore below
$F+2$.

Subtracting $F+2$ from the labels increases height by at most one,
from $h+1$ to at most $h+2$. The height rule gives at most $F+3$
offsets below $F+2$. The prefix supplies $g+1$ such positions, whence
$g\le F+2$.

The first arrow $0\to k$ contains $k-1$ fixed positions, so
$1\le k\le F+1$. All $F$ fixed positions lie between 1 and $j\le g$,
so $F\le g$. We have proved
\[
1\le F\le2,\qquad F\le g\le F+2,\qquad1\le k\le F+1.
\]
In particular $g\le4$. No assumption about the initial height being
$h+1$ was needed.

\subsection{Excluding a minimum initial height}
First exclude event $K$. Under $K$, the initial height is minimum and
$d=0$ or 1: for $d>0$, combine $F\ge d+2$ with $F\le3$; for $d=0$,
$p_0=0$. Thus $p_0$ is either 0 or $n-1$.

The repeated threshold count at $p_0-1$, now with $E=0$, shows that an
exceptional $z$ exists. Take its table $q$, gap $g$, first target $k$,
and fixed-position count $F$.

Suppose the initial height is minimum. Subtracting $k$ from $q$ takes
height $h+1$ to $h$, so exactly $k-1$ offsets of $q$ are below $k$.
All $F$ fixed positions are counted, and every position
$1,\ldots,k-1$ is fixed because the first arrow passes over it.
Consequently
\[
F=k-1,
\]
and there are no other offsets below $k$.

If $k\le g$, position $k$ belongs to the high-depth prefix and is
nonfixed, since it receives the arrow from 0. All fixed positions are
less than $k$, so its arrow must go to $k+1$. This supplies offset 1
below $k$, contradicting the completed count. Thus $g<k$.
But $F\le g$ and $k\le F+1$, so $g=F=k-1$ and the original first label
is $\res{k-g}{n}=1$. This contradicts $p_0\in\{0,n-1\}$. Event $K$
is impossible.

With $E=0$, the preliminary count now gives
$2\le\ind{T}+\ind{Q}$, so both $T$ and $Q$ hold.
If the initial height were still minimum, the geometry just proved
would give $F=g$. Event $Q$ supplies another height-$(h+1)$ offset with
positive gap $v<g$. Between these equal heights, exactly $g-v$ relative
offsets are below $g-v$. But all $F=g$ zero offsets are already counted,
so $g\le g-v$, contrary to $v>0$.

The initial height is therefore $h+1$ and its positive gap lies in the
window.

\subsection{Why the initial gap is 1 or 2}
The exceptional-table bounds imply
\[
-3\le k-g\le1,\qquad p(0)=\res{k-g}{n}.
\]
The value $p(0)=0$ would give $d=0$, and $p(0)=1$ would give
$d=n-1>h+3$. Both are excluded. Hence $k-g$ is $-1,-2$, or $-3$,
so $d=g-k>0$ and $d<g$.

We refine the bound on $F$. Since
\[
k=g-d,
\]
subtracting $k$ from $q$ gives the initial table with the same height.
Exactly $k$ relative offsets of $q$ are below $k$.
All $F$ fixed positions are counted, and the first arrow fixes
$1,\ldots,k-1$, so
\[
k-1\le F\le k.
\]
If $F=k-1$, those are all the fixed positions. The next two prefix
arrows must be $k\to k+1$ and $k+1\to k+2$, since longer arrows would
contain additional fixed positions. Since $F\ge1$, we have $k\ge2$.
The two unit arrows have offset 1 below $k$; together with the $k-1$
zero offsets, they give at least $k+1$ offsets below $k$, a contradiction.
Therefore $F=k$, and $g\le F+2=k+2$ gives
\[
1\le d=g-k\le2.
\]
There are $k-1$ fixed positions before $k$, while $k$ itself is nonfixed,
as it receives the arrow from 0. The last, $k$th fixed position $j$
is therefore after $k$. Thus
\[
0<k<j\le g\le4.
\]

\subsection{Why the initial gap is smallest at height \texorpdfstring{$h+1$}{h+1}}
For $d=1$, no smaller positive integer gap exists. Suppose $d=2$.
Then $g=k+2$ and the last fixed position $j$ is $k+1$ or $k+2$;
all other fixed positions are $1,\ldots,k-1$.

If $j=k+1$, the arrow at $k+2$ goes to $k+3$. If $j=k+2$, the arrow
at $k$ goes to $k+1$. Either case supplies an offset 1. If $k\ge2$,
this offset together with the $k$ zero offsets would give more than
$k$ offsets below $k$. Hence $k=1$.

Offset 1 now occurs at least twice: on the first arrow and on the unit
arrow just found. There is also one fixed position with offset 0, so at
least three offsets are below 2. Gap 1 corresponds to subtracting 2
from this table's entries and would have height
\[
h+1-2+\text{number of offsets below 2}\ \ge\ h+2.
\]
Thus no gap 1 has height $h+1$; the initial gap 2 is indeed smallest
among positive gaps of that height.

Conditions A, B, and D of the lemma are proved. Condition C follows
from the minimum-height scan bound in Section~\ref{sec:counts}.
The initial height is larger than the minimum, so there is no initial
exception: every minimum gap exceeds $h+3$, and its last arrow is
backward with nonzero endpoint. This completes the structural lemma.

Let $Z$ count offsets of height $h$ and $P$ those of height $h+2$.
The mean height is $(n-1)/2=h+1$. Each minimum column is one below
that mean, each height-$(h+2)$ column is one above, and all others equal
it. Therefore
\[
\boxed{Z=P.}
\]

\section{Selecting positions: an upper bound on their number}\label{sec:selected}
Write $p_0=p(0)=n-d$. Select positions $i$ satisfying both
\begin{itemize}
\item $0<p(i)<i$: the original arrow is backward with nonzero endpoint;
\item the offset at $i$ is less than $p_0$.
\end{itemize}
Let $N$ be the number selected. For example, with $n=11$ and $p_0=9$,
the arrow $8\to2$ qualifies, since its offset is $5<9$. The arrow
$2\to0$ does not qualify, since it ends at 0.

We prove $N\le h$. A selected position satisfies
\[
n+p(i)-i<n-d,\qquad p(i)+d<i.
\]
The table $q_{p_0}$ adds $d$ modulo $n$ to the labels. There is no wrap
at a selected position because $p(i)+d<i<n$, so
\[
q_{p_0}(i)=p(i)+d<i.
\]
Each selected position therefore gives a backward arrow in $q_{p_0}$,
whose height is $h+1$ by condition B.

There is one more backward arrow not in the selection. Take $j$ from
condition D. Its offset $z$ implies $\res{p(j)+g}{n}=j$, so
\[
q_{p_0}(j)=\res{p(j)+d}{n}=\res{j-g+d}{n}=\res{j-k}{n}.
\]
Since $0<k<j<n$, the residue is already $j-k$, and
\[
q_{p_0}(j)=j-k<j.
\]
The position $j$ was not selected: its original arrow went forward or
ended at 0.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=11mm,y=13mm]
\foreach \i in {0,...,6}{
 \node[point] (a\i) at (\i,1) {\i};
 \node[point] (b\i) at (\i,-.2) {\i};}
\draw[arr,lxorange] (a2.north) to[bend right=48]
 node[above,font=\small] {$2\to0$: not selected} (a0.north);
\draw[arr] (b2.north) to[bend right=55]
 node[above,font=\small] {$2\to1$: counted} (b1.north);
\node[anchor=east,font=\small] at (-.5,1) {Original};
\node[anchor=east,font=\small] at (-.5,-.2) {Add 1};
\end{tikzpicture}
\caption{How an additional backward arrow can appear. An arrow ending
at 0 is excluded from the original selection; after adding 1, $2\to1$
contributes to the height. This illustrates a local step, not a complete
counterexample.}\label{fig:extra}
\end{figure}

The $N$ selected positions and $j$ yield at least $N+1$ backward arrows,
but the height is $h+1$. Therefore
\[
N+1\le h+1,\qquad\boxed{N\le h.}
\]

\section{Counting offsets: the opposite bound}\label{sec:window}
Now count distinct \emph{values} of offsets. Multiple occurrences of
one value count only once. Take two sets:
\begin{itemize}
\item $M$, the $Z$ offsets of height $h$;
\item $W=\{n-(h+3),\ldots,n-1\}$, the last $h+3$ nonzero residues.
\end{itemize}
Call $W$ the window. For $n=11$, $h=4$, it consists of the seven values
$4,5,6,7,8,9,10$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=13mm]
\node[anchor=west,font=\small] at (0,1.7) {Offset values; shaded values form $W$};
\fill[orange!15] (3.6,.75) rectangle (10.4,1.25);
\foreach \i in {0,...,10}{
 \node[font=\small] (o\i) at (\i,1) {\i};
 \node[point] (p\i) at (\i,-.6) {\i};}
\node[draw=lxorange,circle,inner sep=4pt] at (o5) {};
\draw[arr] (p8.south) to[bend left=35]
 node[above=1mm,font=\small,fill=white,inner sep=1pt] {$p(8)=2$} (p2.south);
\draw[arr,lxorange,dashed] (p8.north)--(o5.south);
\node[anchor=west,font=\small] at (0,0) {Positions};
\node[anchor=west,font=\small] at (0,-2) {Offset of $8\to2$: $2-8+11=5\in W$.};
\end{tikzpicture}
\caption{Offset values and position numbers are different sets of
indices. The arrow from position 8 to position 2 has offset 5.}\label{fig:window}
\end{figure}

Window gaps lie from 1 to $h+3$, while minimum gaps exceed $h+3$ by
condition C. Thus $M$ and $W$ are disjoint, with altogether
\[
Z+h+3
\]
distinct values. We cover them by categories whose sizes can be bounded.

\textbf{Minimum offsets are represented by selected positions.}
By C, the last occurrence has a backward arrow with nonzero endpoint.
Its gap exceeds $h+3$, hence exceeds $d$, so its offset is
$n-g(x)<n-d=p_0$. Both selection conditions hold.

\textbf{Window offsets of height $h+2$.} There are at most $P$, since
there are only $P$ such values in the entire height table.

\textbf{Window offsets of height $h+1$.} First suppose $x$ is present
and take its last occurrence.
\begin{itemize}
\item If $x=p_0$, count one exception.
\item If $x\ne p_0$ and its arrow goes forward or ends at 0, condition D
      gives $x=z$, a second exception.
\item Otherwise the arrow is backward with nonzero endpoint. By B its
      gap is at least $d$. Equality would give $x=p_0$, already counted.
      Hence the gap exceeds $d$, the offset is below $p_0$, and the
      position is selected.
\end{itemize}
If a window value $x$ is absent, Rule 2 gives next height $h$ and next
gap between 0 and $h+2$. Condition C excludes such a minimum height,
including the cyclic transition from $x=n-1$ to $x=0$.
Height $h$ is itself impossible in the window. The categories are complete.
\begin{center}
\begin{tabular}{lc}\toprule
Category&Number of values\\\midrule
Height $h+2$&at most $P$\\
Initial offset $p_0$&at most 1\\
Exceptional offset $z$&at most 1\\
Offsets of selected positions&at most $N$\\\bottomrule
\end{tabular}
\end{center}
The last entry is an upper bound because different selected positions
can share an offset. Therefore
\[
Z+h+3\le P+2+N.
\]
Since $Z=P$,
\[
h+3\le2+N,\qquad\boxed{N\ge h+1.}
\]
Section~\ref{sec:selected} gave $N\le h$ for the same set of positions.
The two bounds are incompatible. For example, $h=4$ would require at
most four and at least five positions.

The odd-counterexample lemma therefore proves the odd upper bound.
The finite case $n=5$ was handled in Section~\ref{sec:five}.

\section{Permutations that attain the bound}\label{sec:witnesses}
Computational examples of extremal rows appear in~\cite{oeisextremal}.
For each $n\ge6$, we now construct a row whose every solution has length
at least $B$ and prove that lower bound uniformly. Start with the reflected row
\[
1,\ 0,\ n-1,\ n-2,\ldots,\ 2.
\]
For \textbf{even} $n$, exchange positions 1 and 2. For $n=6$ this gives
\[
(1,5,0,4,3,2).
\]
For \textbf{odd} $n=2m+1$, take the reflected row's card at position
$m+1$ and put it at position 2, moving the intervening cards at
positions $2,\ldots,m$ one place right. This defines a starting row;
it is not claimed to be an allowed puzzle move. For $n=7$, $m=3$,
the row $(1,0,6,5,4,3,2)$ becomes
\[
(1,0,4,6,5,3,2).
\]
We separately bound swaps and shifts from below. Swaps are counted by
pairs whose order must change. Shifts are counted by repeated leftward
moves of a card, between which the marker must travel almost a full turn.

\section{Counting swaps with two colours}\label{sec:colours}
Let $\rho(i)$ be the original position in the reflected row from which
the card now at $i$ was taken. Its label is
\[
s(i)=\res{1-\rho(i)}{n}.
\]
For even size, $\rho$ just exchanges 1 and 2. For odd size, it puts
index $m+1$ at position 2.

Take any solution of $s$ and retain every card's unrolled target.
For some common integer $C$, the targets have the form
\[
T_i=C-\rho(i)+nk_i,
\]
where $k_i$ specifies the copy of the final position occupied by the
card initially at $i$. Colour $i$ blue if $k_i$ is even and orange if
$k_i$ is odd.

Suppose $i<j$ have the same colour and $\rho(i)<\rho(j)$. Then
$k_j-k_i$ is even and
\[
T_j-T_i=n(k_j-k_i)-\bigl(\rho(j)-\rho(i)\bigr).
\]
The parenthesized difference is between 1 and $n-1$, so
$\lfloor(T_j-T_i)/n\rfloor=k_j-k_i-1$ is odd and nonzero.
This pair contributes at least one periodic inversion.

As in Section~\ref{sec:scan}, a pair $i<j$ contributes
\[
\left|\left\lfloor\frac{T_j-T_i}{n}\right\rfloor\right|.
\]
This counts order violations including periodic copies. Each adjacent
swap changes the total by one, up or down. Eliminating all violations
requires at least the initial inversion count in swaps.

If $a$ positions are blue, the number of same-colour pairs is
\[
\frac{a(a-1)}2+\frac{(n-a)(n-a-1)}2.
\]
Exceptions can occur only at ordinary inversions of $\rho$, where
$\rho(i)>\rho(j)$. There is one such pair for even size and $m-1$ for
odd size, since the relocated card crosses $m-1$ cards.

Same-colour pairs are fewest when the colour classes are as equal as
possible. For $n=2m$ the minimum is $m(m-1)$; for $n=2m+1$ it is $m^2$.
For six positions, a split into three of each colour gives $3+3=6$ pairs.
Subtracting the possible exceptions gives
\begin{center}
\begin{tabular}{lc}\toprule
Number of cards&Necessary swaps\\\midrule
$n=2m$&at least $m^2-m-1$\\
$n=2m+1$&at least $m^2-m+1$\\\bottomrule
\end{tabular}
\end{center}
This applies to every choice of turns $k_i$. It does not assume that
cards use the nearest copies of their target positions.

\section{A lower bound on shifts}\label{sec:lower-shifts}
Follow a card that must move left. After a swap moving it one place left,
the marker is at the card's new position. To move the same card left
again, the marker must reach the preceding circular position. As it
only advances, this takes $n-1$ shifts.

For an arbitrary route, count the first time the card reaches each new
position to the left of its start. Extra rightward motion does not
remove the need to cross those positions. The same count therefore
bounds routes with backtracking.

For example, a card going from position 3 to coordinate 0 must cross
$3\to2$, $2\to1$, and $1\to0$. With $n=7$, the marker can be at the
starts of these successive crossings no earlier than unrolled coordinates
2, 8, and 14. A final shift may still be needed for the required start.

Let $\Lambda$ be the total number of shifts. If the card initially at
$i$ ends at $T_i<i$, counting leftward crossings and the final marker gives
\[
\Lambda\ge n\max(i-1,0)-(n-1)T_i+\res{-s(i)}{n}.
\]
The last term is the number of shifts from the last crossing under
consideration to the nearest allowed final marker; it depends on the
card's label $s(i)$.

For the nearly reflected rows, apply this to cards with the smallest
displacements. Sometimes two cards give the same bound, so changing
the turns of one leaves a restriction supplied by the other.
The exact constants require an additional analysis of initial swaps
and all possible turns. We prove the following lemma.
\begin{quote}
\textbf{Move-count lemma for nearly reflected rows.} Every solution of
the rows in Section~\ref{sec:witnesses} uses at least
\[
3m^2-4m+3\quad(n=2m),\qquad
3m^2-m+1\quad(n=2m+1)
\]
moves in total.
\end{quote}
We first state the bounds for individual cases, then prove them and
check that all possible targets are covered.

For even size, potentially short routes reduce to two cases:
\begin{center}\small
\begin{tabular}{lccc}\toprule
Targets&Swaps at least&Shifts at least&Total at least\\\midrule
Ordinary&$m^2-m-1$&$2m^2-3m+4$&$3m^2-4m+3$\\
Exceptional&$m^2-m$&$2m^2-3m+3$&$3m^2-4m+3$\\\bottomrule
\end{tabular}
\end{center}
The exceptional case requires one more swap but permits one fewer shift;
the total is unchanged. For $n=6$, these are $5+13=18$ and $6+12=18$.

For odd $n=2m+1$, $m\ge3$, the residue $c$ of the total shifts must be
considered. Each case gives at least $3m^2-m+1$ moves. For example, if
$2\le c\le m+1$ and $\varepsilon=(c+m)\bmod2$, one target case gives
\[
\swaps\ge m^2+1-c+\varepsilon,
\qquad
\shifts\ge2m^2+m+c-(2m+1)\varepsilon.
\]
Consequently
\[
\moves\ge3m^2+m+1-2m\varepsilon.
\]
For $\varepsilon=1$ this is the desired $3m^2-m+1$; for
$\varepsilon=0$ it is larger by $2m$. The other target cases give at
least the same bound, as we now prove. The case $n=5$ already follows
from Section~\ref{sec:five}.

\subsection{Which turns are possible in a solution shorter than \texorpdfstring{$B$}{B}}
Start with any purported solution shorter than the bound. Keep each
card's unrolled displacement $u_i$, and let $c$ be the total shifts
modulo $n$. Then
\[
u_i\equiv s(i)+c-i\pmod n,\qquad\sum_i u_i=0.
\]
If some $u_i\le-m-1$, its repeated leftward crossings alone require
at least $m(n-1)$ shifts. Together with the two-colour swap bound,
this reaches the required total. A shorter solution must therefore satisfy
\[
u_i\ge-m\quad\text{for every }i.
\]
For each $c$, choose the least displacement in each residue class that
is at least $-m$. For our rows the resulting table is
\[
v_i=\res{c+1-\rho(i)-i+m}{n}-m.
\]
Each $v_i$ lies in $n$ consecutive integers starting at $-m$, so every
other admissible displacement is
\[
u_i=v_i+na_i,\qquad a_i\ge0,
\]
with integer $a_i$. Balance gives
\[
0=\sum_i v_i+n\sum_i a_i.
\]
For the nearly reflected rows, $\sum_i v_i\ge-n$. Only two balanced
possibilities remain:
\begin{itemize}
\item $\sum_i v_i=0$, and every $a_i=0$;
\item $\sum_i v_i=-n$, and exactly one $a_i=1$.
\end{itemize}
If the sum is positive, balance is impossible. It suffices to check the
base table and, when its sum is $-n$, tables obtained by adding $n$
to one coordinate. This restriction follows from the assumption of a
short solution; it is not imposed in advance.

For example, with $n=7$, $m=3$, $c=3$,
\[
v=(-3,2,-2,-1,-3,1,-1).
\]
The sum is $-7$, so exactly one coordinate must receive 7. Adding 14
to one coordinate or 7 to two coordinates would give sum 7 instead of 0.

To prove the sum bound, first use the unmodified reflection, replacing
$\rho(i)$ by $i$. Its table is
\[
e_i=\res{c+1-2i+m}{n}-m.
\]
For odd $n$, step 2 visits every residue, so $-m,\ldots,m$ each occur
once and $\sum_i e_i=0$.

Modifying the reflection decreases the expression at position 2 by
$m-1$ and increases those at $3,\ldots,m+1$ by one. These changes sum
to zero, so only wraps at the ends of the chosen band affect the total:
\begin{itemize}
\item position 2 receives $n$ if $e_2\le-2$;
\item a position in $3,\ldots,m+1$ loses $n$ if $e_i=m$.
      There is at most one such position, since the values of $e$ are distinct.
\end{itemize}
Thus $\sum_i v_i\ge-n$. More precisely, with
$\varepsilon=(c+m)\bmod2$,
\begin{center}
\begin{tabular}{lc}\toprule
Values of $c$&$\sum_i v_i$\\\midrule
0 and 1&$n\varepsilon$\\
$2\le c\le m+1$&$n(\varepsilon-1)$\\
$m+2$&0\\
$m+3\le c\le2m$&$n(1-\varepsilon)$\\\bottomrule
\end{tabular}
\end{center}
In the middle range, for instance, $e_2=c-3\ge-1$, so no $n$ is added.
The value $e_j=m$ occurs in the modified segment only when $c+m$ is
even, at $j=(c+m+2)/2\in\{3,\ldots,m+1\}$. The sum is then $-n$;
otherwise it is 0.

For even $n=2m$, the unmodified reflection visits every residue of the
appropriate parity twice. Its sum is $-n\varepsilon$.
Swapping positions 1 and 2 decreases one expression by one and
increases the other by one. The lower-end wrap adds $n$ only at
$c=m+1$, and the upper-end wrap subtracts $n$ only at $c=m+2$. Hence
\[
\sum_i v_i=-n\varepsilon+n\ind{c=m+1}-n\ind{c=m+2}.
\]
In the case subtracting $n$, $\varepsilon=0$, so the sum is again
at least $-n$.

\subsection{What changes when one turn is added}
Adding $n$ to one target affects only the $n-1$ pairs containing that
card. Each contribution changes by $+1$ or $-1$. If $b$ decrease, then
\[
\Delta I=(n-1-b)-b=n-1-2b.
\]
Here $b$ equals the card's backward-crossing count before the added
turn. For a balanced table with every displacement at least $-H$,
Section~\ref{sec:counts} bounds this count by $H$.

If $v$ has sum $-n$, first add one to every displacement. The result
is balanced, and target differences and inversion count are unchanged.
All displacements are at least $1-m$, so take $H=m-1$. Adding a turn
to any one coordinate therefore increases the inversion count by at
least one for $n=2m$, and at least two for $n=2m+1$.

\subsection{Even size: excluding the bottom of the band}
Let $n=2m$ and suppose a displacement is $-m$. At a position $i\ge3$,
the label is $1-i$ modulo $n$. Substitute $T_i=i-m$ in the shift bound:
\[
\Lambda\ge(2m-1)m+2i-2m-1.
\]
Combining with $I\ge m^2-m-1$ gives
\[
I+\Lambda\ge3m^2-4m+2i-2\ge3m^2-4m+4,
\]
which exceeds the desired $3m^2-4m+3$. Position 0 also gives a sufficient
bound. In a purported shorter route, $-m$ can therefore occur only
at position 1 or 2.

At both positions, $i+\rho(i)=3$. The residue condition for $-m$
gives $c\equiv m+2\pmod{2m}$. The base sum is then $-n$, so one turn
must be added to one coordinate. Its base inversion count is $m^2-m$,
and adding a turn increases it by at least one:
\[
I\ge m^2-m+1.
\]
The card at position 1 or 2 gives
\[
\Lambda\ge(2m-1)m-2m+2=2m^2-3m+2.
\]
Together these yield
\[
I+\Lambda\ge3m^2-4m+3.
\]
Thus a shorter route has no displacement $-m$, leaving the narrower band
\[
u_i\ge1-m.
\]

\subsection{Even size: ordinary and exceptional final markers}
Choose residue representatives from $1-m$ to $m$:
\[
w_i=\res{c+1-\rho(i)-i+m-1}{2m}-(m-1).
\]
Their sum is nonnegative. Balance permits no added turns, so necessarily
$u=w$.

For the unmodified reflection, the expressions $c+1-2i$ decrease by two,
visiting each residue of the required parity twice. Their representatives
in this band sum to $2m$ if $c+m$ is odd and to 0 if it is even.
The swap at positions 1 and 2 changes only two terms; it can decrease
the sum by a full period only at $c\equiv m+3\pmod{2m}$. Precisely,
\[
\sum_i w_i=n\varepsilon+n\ind{c=m+2}
             -n\ind{c=\res{m+3}{n}},
\]
where $\varepsilon=(c+m)\bmod2$. The positive correction is the wrap
of modified position 1 through the lower end, and the negative one
is the wrap of position 2 through the upper end.

Residue $c=m+2$ gives positive sum and is excluded. All others allow
only two cases:
\begin{enumerate}
\item $c$ and $m$ have the same parity;
\item $c\equiv m+3\pmod{2m}$.
\end{enumerate}
In the first case, displacement $1-m$ occurs at position 0 or at a
position $j\ge m+2$. To verify this, solve
\[
c+1-\rho(j)-j\equiv1-m\pmod{2m}.
\]
At unchanged positions $\rho(j)=j$, so $2j\equiv c+m\pmod{2m}$.
The two solutions differ by $m$. If one lies at a modified position
1 or 2, the other remains near the end; the boundary case gives position 0.

For $j\ge m+2$, the shift bound gives
\[
\Lambda\ge(2m-1)(m-1)+2j-2m-1
\ge2m^2-3m+4.
\]
Position 0 gives at least as much. Adding $I\ge m^2-m-1$ yields
\[
I+\Lambda\ge3m^2-4m+3.
\]
In the second case the displacement table is explicit:
\begin{center}
\begin{tabular}{lc}\toprule
Position&Displacement\\\midrule
0&$4-m$\\
1 and 2&$1-m$\\
$3\le i\le m+1$&$m+4-2i$\\
$m+2\le i\le2m-1$&$3m+4-2i$\\\bottomrule
\end{tabular}
\end{center}
Here $I\ge m^2-m$. The first three cards delay the subsequent swap
queue. Counting that delay gives at least $(n-1)(m-2)+2$ shifts before
the swaps finish. Yet the total shift count must have residue $m+3$.
The preceding number $(n-1)(m-2)+1$ already has that residue but is one
too small. The next allowed count adds $n$:
\[
\Lambda\ge(n-1)(m-2)+1+n=2m^2-3m+3.
\]
Again $I+\Lambda\ge3m^2-4m+3$. The required final residue turns a
shortage of one shift into the need for an extra full turn.

For $n=6$, the table is $(1,-2,-2,1,-1,3)$. Finishing the swaps requires
at least seven shifts. The final residue is 0, so the next admissible
shift count is 12; with six swaps this gives 18 moves.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9mm,y=10mm]
\draw[arr] (-.5,0)--(12.7,0);
\foreach \i in {0,...,12}{\draw (\i,.08)--(\i,-.08);\node[below,font=\scriptsize] at (\i,-.08){\i};}
\foreach \i in {0,6,12}{\fill[lxblue] (\i,0) circle (2.7pt);}
\draw[lxorange,very thick] (7,0)--(7,1.1);
\node[above,font=\small] at (7,1.1) {At least 7 shifts to finish swaps};
\draw[arr,lxblue] (7,.5)--node[below,font=\small] {next multiple of 6}(12,.5);
\node[below,font=\small] at (6,-1) {$6$ swaps $+\ 12$ shifts $=\ 18$ moves};
\end{tikzpicture}
\caption{For six cards, six shifts cannot suffice, since the swaps
require at least seven. The final marker requires a multiple of six,
so at least twelve shifts are necessary.}\label{fig:phase}
\end{figure}

\subsection{Odd size: all final residues}
Let $n=2m+1$, $m\ge3$. The base table remains
\[
v_i=\res{c+1-\rho(i)-i+m}{2m+1}-m.
\]
Partition the possible $c$ into three disjoint ranges:
\begin{itemize}
\item outer: $c=0,1$ or $m+3\le c\le2m$;
\item middle: $2\le c\le m+1$;
\item the remaining value $c=m+2$.
\end{itemize}
In the outer range balance permits only the base table. For $c\le1$,
$c+m$ must be even; for $c\ge m+3$, it must be odd. In either case,
a position $t\ge m+2$ has displacement $-m$:
\[
t=\frac{c+3m+2}{2}\quad(c\le1),\qquad
 t=\frac{c+m+1}{2}\quad(c\ge m+3).
\]
Substitution in the shift bound gives $\Lambda\ge2m^2+2$. Thus
\[
I+\Lambda\ge(m^2-m+1)+(2m^2+2)=3m^2-m+3,
\]
two moves above the required bound.

In the middle range put $\varepsilon=(c+m)\bmod2$. The base inversion
count satisfies
\[
I(v)\ge m^2+1-c+\varepsilon.
\]
To obtain the improvement over the general two-colour bound, observe
that position 2 has turn number zero in the base table. Each position
$j$ with
\[
\left\lfloor\frac{c+m+2}{2}\right\rfloor<j\le m+1
\]
has turn number 1: the expression $c+m+2-2j$ is negative but greater
than $-n$, so taking its residue adds exactly $n$. There are
\[
K=\left\lfloor\frac{m-c+1}{2}\right\rfloor
\]
such positions.

Each pair $(2,j)$ is reversed by the modification of the reflection,
since $\rho(2)=m+1>j-1=\rho(j)$. These positions have different colours,
with turns 0 and 1. The coarse bound subtracted one for every reversed
pair, even a different-colour pair that had contributed zero before
subtraction. Here the actual contribution is at least one: for opposite
colours and reversed order, the floor of the target difference divided
by $n$ is an odd integer. We can replace the coarse contribution $-1$
by $+1$, an improvement of two for each of the $K$ pairs. Hence
\[
I(v)\ge m^2-m+1+2K=m^2+1-c+\varepsilon.
\]
The equality $2K=m-c+\varepsilon$ follows by checking the two parities
of $c+m$.

There are two distinct positions with displacement $\varepsilon-m$.
One is in the modified segment:
\[
j=\frac{c+m+2-\varepsilon}{2}.
\]
The other is $j+m$ if $j+m<n$, and position 0 in the boundary case.
Both follow by substituting into $v$.

If no turn is added, the second position gives
\[
\Lambda\ge2m^2+m+c-(2m+1)\varepsilon.
\]
The total is at least
\[
3m^2+m+1-2m\varepsilon\ge3m^2-m+1.
\]
If a turn is added, balance is possible only for $\varepsilon=0$.
The swap count increases by at least two:
\[
I\ge m^2+3-c.
\]
Only one coordinate receives the turn, so at least one of the two
coordinates just found is unchanged. Even the weaker shift bound gives
\[
\Lambda\ge2m^2+c-m-1,
\]
and therefore
\[
I+\Lambda\ge3m^2-m+2.
\]
Finally, at $c=m+2$, the base table is balanced:
\begin{center}
\begin{tabular}{lc}\toprule
Position&Displacement\\\midrule
0&$2-m$\\
1&$-m$\\
2&0\\
$3\le i\le m+1$&$m+4-2i$\\
$m+2\le i\le2m$&$3m+4-2i$\\\bottomrule
\end{tabular}
\end{center}
No turn can be added, since it would make the sum positive. The first
two cards give a delay of at least $(n-1)(m-1)+1$ shifts before the
swaps finish. The preceding count $(n-1)(m-1)$ already has the required
residue $m+2$. Another full period is needed:
\[
\Lambda\ge(n-1)(m-1)+n=2m^2+1.
\]
Together with $I\ge m^2-m+1$ this gives $3m^2-m+2$. All final residues
have now been covered.

\subsection{Why the first cards delay the entire scan}
Consider the first $r$ cards, initially at $0,\ldots,r-1$, and suppose
each needs at least $q$ backward swaps (we assume $q\geq 1$). Assume the next target, at
position $r$, exceeds all the preceding targets. We prove that the scan
cannot finish before shift
\[
q(n-1)+r-1.
\]
During the first sweep, the scan carries the largest target seen so far
to the right. Call its card the carried card. After inspecting the first
$r$ cards, the carried card's remaining backward count is the minimum
of those cards' initial backward counts.

This is checked one comparison at a time. If the next target is smaller,
the carried card moves right and the smaller card performs one backward
swap. The carried card's backward count is unchanged. If the next target
is greater, its card becomes the carried card. A card with the greater
adjacent target has no more backward predecessors. Each step therefore
preserves the minimum of the counts seen so far.

At the boundary before $r$, the next target exceeds all preceding ones.
The old carried card remains at $r-1$ and still needs at least $q$
leftward swaps. The marker is already at $r-1$, comparing with the right
neighbour. To perform the first leftward swap, it must reach the previous
circular position, taking $n-1$ shifts. Each further backward swap costs
at least another $n-1$ shifts. This gives $(r-1)+q(n-1)$.

Backtracking or skipped swaps cannot produce earlier completion, because
Section~\ref{sec:scan} compares the scan with every schedule for the
same targets.

Apply this to the two exceptional tables. In the even case take
$r=3$, $q=m-2$. Cards 1 and 2 have displacement $1-m$, so each needs
at least $m-1$ backward swaps. Card 0 has at least $m-2$ backward
predecessors, supplied by copies of the last $m-2$ targets from the
preceding turn. The target at position 3 exceeds the first three.
The delay is $(n-1)(m-2)+2$.

In the odd case take $r=2$, $q=m-1$. Card 1 has displacement $-m$.
Card 0 has at least $m-1$ backward predecessors from copies of the last
$m-1$ targets on the preceding turn. The target at position 2 is 2 and
exceeds the first two. The delay is $(n-1)(m-1)+1$.

\subsection{Counting inversions in the exceptional tables}
For even size the targets form three blocks:
\begin{itemize}
\item the first three are $4-m,\ 2-m,\ 3-m$;
\item the next $m-1$ decrease from $m+1$ to 3 in steps of one;
\item the last $m-2$ decrease from $2m+2$ to $m+5$ in steps of one.
\end{itemize}
The first block has two inversions. Every pair within either decreasing
block is an inversion. Every pair from the first and last blocks has
target difference at least $n$ and less than $2n$, contributing one.
All other between-block pairs contribute zero. Thus
\[
I=2+\frac{(m-1)(m-2)}2+\frac{(m-2)(m-3)}2+3(m-2)=m^2-m.
\]
For odd size the first targets are $2-m,\ 1-m,\ 2$, followed by two
decreasing blocks of $m-1$ cards each. Contributions come from one
inversion among the first three, all within-block pairs, and pairs of
the first two targets with the last block:
\[
I=1+2\cdot\frac{(m-1)(m-2)}2+2(m-1)=m^2-m+1.
\]
For the even boundary table $c=m+2$, every displacement is one less than
in the exceptional table. A common shift leaves target differences
unchanged, so its inversion count is also $m^2-m$.

\subsection{A complete seven-card example}
For the row $(1,0,4,6,5,3,2)$ we have $m=3$. The seven possible final
residues give the following cases:
\begin{center}
\begin{tabular}{clc}\toprule
$c$&Displacements&Moves at least\\\midrule
0&Balance impossible in the chosen band&--\\
1&Base table&27\\
2&Base table&25\\
3&One coordinate increased by 7&26\\
4&Base table&25\\
5&Exceptional table&26\\
6&Base table&27\\\bottomrule
\end{tabular}
\end{center}
``Balance impossible'' does not prohibit sorting with that final residue.
It means that such a route has already been excluded from the class of
putative solutions shorter than 25 moves. Every route therefore uses
at least 25 moves.

In each case the swap and shift bounds apply to the same target table,
so their sum bounds the length of that solution.

\section{Combining the bounds}\label{sec:conclusion}
For even $n=2m$, the upper bound from Section~\ref{sec:even-upper} and
the lower bound from Section~\ref{sec:lower-shifts} agree:
\[
D(2m)=3m^2-4m+3.
\]
Substituting $m=n/2$ gives
\[
D(n)=\frac34 n^2-2n+3.
\]
For odd $n=2m+1$, Sections~\ref{sec:odd-structure}--\ref{sec:window}
and the lower bound give
\[
D(2m+1)=3m^2-m+1.
\]
Substituting $m=(n-1)/2$ gives
\[
D(n)=\frac34 n^2-2n+\frac94.
\]
The upper bound applies to every starting row. The lower bound applies
to every solution of the rows in Section~\ref{sec:witnesses}.
Their agreement proves the diameter formula for every $n\ge6$.
Section~\ref{sec:five} supplies $n=5$.

\section{Formalization and computational provenance}
\label{sec:lean}

An accompanying  code~\cite{lxformalization} in Lean~4\cite{lean4}, using
Mathlib~\cite{mathlib}, proves the exact directed diameter. The source version cited here is commit
\begin{quote}\small
\texttt{9e04062fc06c6c1009295a8047e0ca52dd017456}.
\end{quote}
Its toolchain is Lean~4.34.0 with Mathlib~v4.34.0.

The public entry point is \texttt{LX/SharpDiameterAll.lean}. The commands
\begin{verbatim}
lake build LX
lake env lean VerifyLXExact.lean
\end{verbatim}
check the development and the full public theorem types. The axiom audit
at this commit checks 4593 project theorems, including generated
auxiliary declarations, and permits only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.


\section{Acknowledgements}
We thank the members of the CayleyPy collaboration for useful related discussions. F.L.-M. also thanks A. Guerrieri for discussions. The work of F.L.-M. was supported by the
STFC grants APP69281 and ST/C004225/1. F.L.-M. is grateful to Anthropic for access to
their models through the Claude Team plan for scientists. I. L. thanks V. Kirova for computations using equipment of the National Research Nuclear University MEPhI
high-performance computing cluster.

\clearpage

{\raggedright
\bibliographystyle{unsrturl}
\bibliography{references}
}

\end{document}